\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\author{Sultan Zhanakhmetov\\[2pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID: 0009-0001-4191-7689}}
\newcommand{\R}{\mathbb R}

\newcommand{\HH}{\mathcal H}
\newcommand{\ind}{\mathbf1}
\newcommand{\eps}{\varepsilon}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Tr}{\operatorname{tr}}

\title{Sharp singular-value asymptotics for power-law\\diffusion on a rod with one point sensor}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A point sensor on a rod records a sum of decaying modes. For the heat equation, sine modes correspond to zero temperature at both ends and cosine modes to thermally insulated ends. We determine the individual singular values of the observation map for decay rates $n^\alpha$ and modal weights $n^{-m}$ with $b=2m+\alpha-1>0$. At a fixed interior position the squared singular values acquire the factor $d_\theta^b$, where $d_\theta$ is the density of visible modes. The result holds at infinite time for every $\alpha>0$ and on each fixed finite observation interval for $\alpha>1$. We obtain the asymptotic maximum over moving sine sensors and prove that either endpoint maximizes every singular value for cosine sensors. The proof uses a weighted extension of counting and sampling estimates for Cauchy matrices.
\end{abstract}

\section{Introduction}
Consider the initial temperature of a rod as an unknown function and the temperature trace at one point as the data. We consider both ends held at zero temperature (sines) or both ends insulated (cosines). A spatial mode with a node at the sensor gives no signal. Even when no mode vanishes, infinitely many modes can have very small amplitudes at the sensor. We ask how these effects change the $k$th singular value of the observation operator as $k$ increases. This criterion measures the strength of the $k$th singular direction. It does not measure the accuracy of a particular reconstruction algorithm.

Dolecki \cite{Dol} studied the arithmetic of point observability for the heat equation. For observation from finitely many points and an account of Dolecki's result see Green et al.\ \cite[Section 3.1]{Green}. The anonymous preprint \cite[Corollary 6]{HM} gives $\log\sigma_k\sim-(\pi/2)\sqrt k$ at every interior point for the ordinary Dirichlet heat equation with observation starting at time zero. We resolve the dependence on position at the level of the multiplicative constant. We also consider other powers of the spectral Laplacian and allow an additional weight on the initial modes.

The method originates in our work on diffusion Gramians \cite{Z24}, where the eigenvalue count is computed from a logarithmic gas on the grid with at most one particle per node. It was extended to longer-range interactions in \cite{Z25} and to general powers in \cite{C26}. The gas picture also suggests the factor in Theorem~\ref{main}. In the dilute region only the average of the squared amplitudes over modes matters. In the saturated region the density of visible modes limits the number of particles. These two effects combine to $d_\theta^b$. The proof below does not use this heuristic.

The proof uses the estimates in Sections 5--7 of \cite{C26}. Two ingredients are needed beyond the unweighted eigenvalue formula. One controls the contribution of a short range of logarithmic indices at the spectral threshold. The other averages bounded weights with a power saving in their partial sums. A deletion argument then treats arbitrarily small nonzero weights without restrictions on irrational approximation.

\subsection{Model and main theorem}
Let $\alpha>0$, $m\in\R$, $b=2m+\alpha-1>0$ and $0<T\le\infty$. For $\theta\in[0,1]$ let $\mathcal O_{\theta,T}$ take the $n$th unit vector of $\ell^2(\{1,2,\ldots\})$ to
\[
 \sqrt{2/\pi}\,n^{-m}\psi(n\theta)e^{-n^\alpha s},\qquad
 0<s<T,\qquad \psi(z)=\sin(\pi z)\ \text{or}\ \cos(\pi z).
\]
For $m=0$ this is observation at $\pi\theta$ of the semigroup generated by the negative spectral power $-(-\partial_{xx})^{\alpha/2}$ on $(0,\pi)$, with the constant cosine mode removed. General $m$ introduces a spectral weight. The sum of squared column norms is bounded by $\pi^{-1}\sum n^{-1-b}$, so the map is Hilbert--Schmidt. Put
\[
 E_k=\pi^{-1}C(\alpha,b)k^{-b/2}e^{-\pi\sqrt{2bk/\alpha}}
\]
where, using Theorem 1.1 of \cite{C26},
\[
 C(\alpha,b)=\frac{2\pi}{\alpha}\left[
 e\,2^{1/\alpha}\,\frac{\mathrm B(1/2+1/(2\alpha),1/2)}{\sqrt{2\alpha b}}
 \right]^b .
\]
Here $\mathrm B$ denotes Euler's beta function. Singular values are listed in decreasing order with multiplicity starting at one. For $0<\theta<1$ let $d_\theta$ be the natural density of modes with $\psi(n\theta)\ne0$.

\begin{theorem}\label{main}
Assume either $T=\infty$ or $0<T<\infty$ and $\alpha>1$. For fixed interior $\theta$,
\[
 \lambda_k(\mathcal O_{\theta,T}^*\mathcal O_{\theta,T})
 =\sigma_k(\mathcal O_{\theta,T})^2\sim d_\theta^b E_k .
\]
At an irrational point $d_\theta=1$. At a reduced fraction $p/q$, the sine case has $d_\theta=1-1/q$. For cosine the same value holds for even $q$ and $d_\theta=1$ for odd $q$. For sine the maximum of the squared singular value over all positions is asymptotic to $E_k$. For cosine the maximum is attained at both endpoints for every $k$ and is asymptotic to $2E_k$.
\end{theorem}
At $\alpha=2,m=0$ the sine multiplier for the singular value is $\sqrt{d_\theta}$. At $\alpha=4,m=0$ it is $d_\theta^{3/2}$, with $d_\theta^3$ for the Gramian. For the sine basis, $d_\theta$ is one minus Thomae's function. The heat equation corresponds to $\alpha=2$. The fourth-order example is the spectral square of the Dirichlet Laplacian, with $u=u_{xx}=0$ at both endpoints for smooth solutions. Other fourth-order boundary conditions can have different eigenfunctions.

\begin{corollary}[Number of components above a threshold]\label{countcor}
Under the assumptions of Theorem~\ref{main}, put
$N_\theta(\delta)=\#\{k:\sigma_k(\mathcal O_{\theta,T})>\delta\}$.
Fix an irrational $\theta$ and a reduced rational $\theta'=p/q$, both interior, with the same boundary conditions and parameters. As $\delta\downarrow0$, with $u=\log(1/\delta)$,
\[
 N_\theta(\delta)-N_{\theta'}(\delta)
 =\frac{2\alpha}{\pi^2}u\log(1/d_{\theta'})+o(u).
\]
The relative effect is small. Dividing by $N_\theta(\delta)$ gives
$b\log(1/d_{\theta'})/u+o(1/u)$.
\end{corollary}

\subsection{Fixed positions and moving sensors}
For sine modes every fixed irrational position is asymptotically optimal. This does not give a uniform equivalent over irrational positions. To see the issue, let $\delta=|\theta-\theta'|$ and choose $0<\eta<\min(1,b/2)$. The squared Hilbert--Schmidt distance is bounded by
\[
 C\sum_{n\ge1} n^{-1-b}\min(1,n^2\delta^2)
 \le C_\eta\delta^{2\eta}\sum_{n\ge1}n^{-1-b+2\eta}.
\]
Take $\theta_k=1/2+\sqrt2\,2^{-k}$ for $k\ge2$. The Lipschitz bound for singular values in operator norm gives a difference from the midpoint of $O(2^{-k\eta})=o(\sqrt{E_k})$. Hence the squared ratio tends to $2^{-b}$ along these irrational positions, although it tends to one at every fixed irrational position. Section 5 compares the midpoint with the fixed point $0.500001$.

\paragraph{Small indices.}
A maximizer of a low-index singular value need not follow the asymptotic ranking. In the heat case the midpoint hides half the sine modes, yet the computation in Section 5 gives a larger second singular value there than at $\sqrt2-1$. The theorem supplies no finite-index bound on the error of the asymptotic ranking.

\section{Estimates from the general grid theorem}
On a fixed separated grid $y_j=j+O(1)$, $j\ge0$, positive and increasing, take the space $\HH$ with kernel $\tfrac12\sech(\alpha(x-x')/2)$ and the map
$(Uf)_j=y_j^{-(1+b)/2}f(\log y_j)$. Write $A=U^*U$, $P=UU^*$, $A_E=U^*\ind_E U$, $R_t=e^tP(1+e^tP)^{-1}$, $\tau=e^{-t}$, $I=\pi^2/\alpha$, $\rho=\min(1,\alpha)$, $J=\lceil 2t^{12/\rho}\rceil$. Let $N_B(t)$ count the eigenvalues of $B$ strictly above $\tau$. By Sections 5--7 of \cite{C26},
\[
 N_A(t)=L(t)+o(t),\qquad \Tr R_t=L(t)+o(t),\quad
 L(t)=\frac{t^2-2bt\log t+2(\gamma_0+b)t}{2bI}.
\]
Here $c=\log(2\pi/\alpha)$ and $\gamma_0=c+b(\log 2)/\alpha+b\log[(\pi/\alpha)\mathrm B(1/2+1/(2\alpha),1/2)]$ as in Section 1 of \cite{C26}. In particular, for $t_k=-\log(\pi E_k)$ and fixed $h$,
\begin{equation}\label{invert}
 N_A(t_k+h)=k+h t_k/(bI)+o(t_k).
\end{equation}

\begin{lemma}\label{head}
Let $E$ be contained in $[0,J)$ and at most one additional index interval $[l,u]$ with $J\le l\le u$ and $u/l\le Ct^a$ for fixed $C,a>0$. Uniformly in $E$, for fixed $B>0$ and $\Pi=\ind_{[0,B\tau]}(A)$ we have $\Tr(\Pi A_E\Pi)=o(t\tau)$.
\end{lemma}
\begin{proof}
At $s=t,t+1$ on the common range $j\ge J$, Lemma 5.1 and Proposition 6.1 of \cite{C26} give
\[
 (R_s)_{jj}=(1+O(t^{-2}))y_j^{-1}Q(s-b\log y_j),
\]
where $Q$ is nondecreasing, $0\le Q(v)\le e^v/2$ and $Q(v)=(v+c)/I+o(1)$ at positive infinity. The factor two in $J$ ensures the range works for both parameters. Comparing the decreasing summand with the integral by shifting the indices by bounded integers costs $O(t/J)$. The relative error sums to $O(1)$. Thus the tail equals $(s+c-b\log J)^2/(2bI)+o(t)$ by integration. Its increment is $t/(bI)+o(t)$, agreeing with the full increment to $o(t)$. Below $J$ the increment therefore sums to $o(t)$. Beyond $J$ the diagonal increments are $O(1/y_j)$ by boundedness of $Q(v+1)-Q(v)$ and the relative error bound. The extra interval contributes $O(1+\log(u/l))$. All increments are nonnegative. Finally
\[
 \sum_{j\in E}(R_{t+1}-R_t)_{jj}=\Tr A_E^{1/2}
 \frac{(e-1)e^t}{(1+e^{t+1}A)(1+e^t A)}A_E^{1/2}
 \ge\frac{e-1}{(1+eB)(1+B)\tau}\Tr(\Pi A_E\Pi)
\]
by the resolvent identity, cyclicity and spectral calculus.
\end{proof}

For a self-adjoint operator $B$ write $B[f]=\langle Bf,f\rangle$ and $\mathcal B_t[f]=A[f]+\tau\|f\|_{\HH}^2$.
\begin{lemma}\label{abel}
Let $H\ge J$, $0<\eps\le1$ and $|v_j|\le C_0$ with
$|\sum_{j=H}^l v_j|\le M(l+1)^{1-\eps}$ for every $l\ge H$. Then
\[
 \left|\sum_{j\ge H}v_j y_j^{-1-b}|f(\log y_j)|^2\right|
 \le C(tM H^{-\eps}+t^{-3})\mathcal B_t[f]
\]
with constant independent of $M,H,t$ and the particular weights.
\end{lemma}
\begin{proof}
Put $M_t(x)=\exp(-t^3e^{-\rho x/2})$, $h(x)=e^{-bx/2}M_t(x) f(x)$.
The masked sampling and derivative estimates in the proof of Lemma 5.1 of \cite{C26} give
\[
 (1-Ct^{-2})\|h\|_2^2\le A[f]+Ce^{-2t}\|f\|_{\HH}^2,\qquad
 \|h'\|_2\le Ct\|h\|_2+Ce^{-3t}\|f\|_{\HH}.
\]
Apply summation by parts to $p(z)=z^{-1}|h(\log z)|^2$. The last boundary term is $O(M N^{-\eps}\|h\|_\infty^2)$ at index $N$, tending to zero since $h\in H^1$. The other terms are bounded by
\[
 CM\int_{y_H}^\infty z^{1-\eps}|p'(z)|\,dz
 \le CM y_H^{-\eps}(\|h\|_2^2+2\|h\|_2\|h'\|_2)
 \le CtM H^{-\eps}\mathcal B_t[f].
\]
Here $z\asymp j+1$ between consecutive nodes. Since $1-M_t(\log y_j)^2\le2t^3y_j^{-\rho/2}=O(t^{-3})$ on the tail, removing the mask costs $O(C_0 t^{-3}) A[f]$.
\end{proof}
\section{Transferring the counting formula}
For bounded nonnegative weights define $A_w=U^*\operatorname{diag}(w_j)U$.
Its positive eigenvalues are those of the matrix
$\big(\sqrt{w_iw_j} (y_i y_j)^{-m}/(y_i^\alpha+y_j^\alpha)\big)_{i,j\ge0}$.

\begin{proposition}\label{transfer}
Under the grid assumptions above, suppose $0<c_0\le w_j\le C_0$ and, for some $0<\eps\le1$,
\[
 \sum_{j<N}(w_j-\bar w)=O(N^{1-\eps}).
\]
Then $N_{A_w}(t)=L(t+\log\bar w)+o(t)$ and
$\lambda_k(A_w)\sim\bar w\pi E_k$.
\end{proposition}
\begin{proof}
Normalize by $\bar w>0$, renaming the bounds so that the mean is one.
Choose $a>12/\rho+1/\eps$, $H=\lceil t^a\rceil$ and $E=[0,H)$ on the index set.
Lemma~\ref{head} applies with the additional interval $[J,H-1]$.
Split $A_w-A=V+W$ according to $E$ and its complement. For all $x,y\in\HH$,
\begin{align}
 |\langle Vx,y\rangle|&\le C\sqrt{A_E[x]A_E[y]},\nonumber\\
 |\langle Wx,y\rangle|&\le\eta_t\sqrt{\mathcal B_t[x]\mathcal B_t[y]},
 \qquad \eta_t=o(1).\label{forms}
\end{align}
The first bound is Cauchy--Schwarz. For the second, subtract the two prefix sums to apply Lemma~\ref{abel} with $M=O(1)$. The diagonal bound gives the norm bound for $(A+\tau I)^{-1/2}W(A+\tau I)^{-1/2}$ by self-adjointness.

Fix $0<\delta<1$. In any spectral subspace of $A$ contained in $[0,B\tau]$ for fixed $B$, remove the eigenspaces of its compression of $A_E$ above $\eta\tau$, for fixed $\eta>0$. By Lemma~\ref{head} their total dimension is $o(t\tau)/(\eta\tau)=o(t)$. On the remaining space $A_E[y]\le\eta\tau\|y\|^2$.

Apply this first to $[0,(1-\delta)\tau]$. There $A_w[y]\le(1-\delta+C\eta+2\eta_t)\tau\|y\|^2$ after removal. Taking $\eta$ sufficiently small, the min--max principle gives
\[
 N_{A_w}(t)\le N_A(t-\log(1-\delta))+o(t).
\]
For the reverse inequality fix $B>\max(1+\delta,2/c_0)$. Take $x$ in the spectral space above $B\tau$ and $y$ in the retained part of $((1+\delta)\tau,B\tau]$. Orthogonality gives $\langle Ax,y\rangle=0$. We have
\begin{align*}
 A_w[x]&\ge c_0 A[x],\\
 A_w[y]&\ge(1+\delta-C\eta-(B+1)\eta_t)\tau\|y\|^2,\\
 |\langle A_w x,y\rangle|
 &\le \big(C\sqrt\eta+\sqrt{(1+1/B)(B+1)}\,\eta_t\big)
 \sqrt{A[x]}\sqrt\tau\|y\|.
\end{align*}
Indeed $A_E\le A$ and \eqref{forms} controls both mixed terms.
Writing $b_t$ for the parenthesis, twice the mixed term in modulus is at most
$c_0A[x]/2+2b_t^2\tau\|y\|^2/c_0$. Choose $\eta$ small and then $t$ large.
Since $c_0 B/2>1$, the form exceeds $\tau\|x+y\|^2$ on every nonzero such sum. Thus
\[
 N_{A_w}(t)\ge N_A(t-\log(1+\delta))-o(t).
\]
By the counting estimate, a fixed shift $h$ changes the count by $ht/(bI)+o(t)$. Divide the two bounds after subtracting $L(t)$ by $t$ and let $\delta\downarrow0$.
Equation \eqref{invert} at $t_k\pm h$ for arbitrary fixed $h>0$ now brackets the $k$th eigenvalue between $e^{-t_k-h}$ and $e^{-t_k+h}$ for large $k$. Restoring $\bar w$ proves both claims.
\end{proof}

\section{Proof of Theorem~\ref{main}}
First take infinite time. Changing column signs preserves the spectrum. For modes $n_j$ and weights $w_j=2\psi(n_j\theta)^2$, the Gram entries after changing signs are
\[
 \frac{\sqrt{w_iw_j}}{\pi}\frac{(n_i n_j)^{-m}}{n_i^\alpha+n_j^\alpha}
 =\frac{D^{1+b}}{\pi}\sqrt{w_iw_j}\,P_{ij}
 \qquad (y_j=D n_j).
\]
Whenever $y_j$ satisfies the grid conditions and Proposition~\ref{transfer} applies, the squared singular values divided by $E_k$ tend to $D^{1+b}\bar w$. Decreasing any weights or deleting columns gives a lower bound by comparison on the output space, where the Gram operator is a sum of positive rank-one operators.

For rational interior $\theta=p/q$ the weights over one period sum to $q$. Sine vanishes on one residue, and cosine vanishes precisely when $np\equiv q/2\pmod q$, possible on one residue for even $q$ only. Delete zeros and take $D=d_\theta$. Then $D n_j=j+O(1)$ with gaps at least $D$, and periodic weights have positive minimum and mean $1/D$. The factor is $D^b$.

For irrational $\theta$, on each block of consecutive modes the sum of $2\psi(n\theta)^2-1$ is bounded in modulus by $c_\theta=1/|\sin(\pi\theta)|$ by the geometric sum. Adding a fixed $\eta>0$ to all weights gives an upper bound with multiplier $1+\eta$ on the full grid. Let $\eta\downarrow0$.
For a lower bound fix an integer $l>c_\theta+2$. Delete one smallest weight per consecutive block of length $l$ starting at mode one. The circular distances of distinct phases in a block are at least
$\delta_l=\min_{1\le h<l}\operatorname{dist}(h\theta,\mathbb Z)>0$.
At most one phase is strictly within $\delta_l/2$ of the zero modulo one. Thus the remaining weights are at least $2\sin^2(\pi\delta_l/2)$. Their block sum is at least $l-c_\theta-2$. Reduce them by a common factor in each block so the sum is exactly this value. The factor is at least $(l-c_\theta-2)/(2l)$. With $D=(l-1)/l$ the scaled nodes obey the grid assumptions. The retained weights have bounded discrepancy by construction. Hence the lower limit of the squared ratio $\sigma_k^2/E_k$ is at least
\[
 D^{1+b}\frac{l-c_\theta-2}{l-1}\longrightarrow1 .
\]
Here $k$ tends to infinity first. No Diophantine estimate is required.

\paragraph{Moving sine sensors.}
On the fixed full grid $y_j=j+1$, write $v=\min(\theta,1-\theta)>0$ and $w_j=1-\cos(2\pi(j+1)v)$. Choose $H=\max(J,\lceil t^3/v\rceil)$. For the tail $w_j-1$, Lemma~\ref{abel} with $\eps=1$ and $M=1/(2v)$ gives a uniform $O(t^{-2})\mathcal B_t$ error. Since $w_j\le1$ for $j+1\le1/(4v)$ and $w_j\le2$ everywhere,
\[
 A_w[f]\le A[f]+A_E[f]+O(t^{-2})\mathcal B_t[f],\quad
 E=[0,J)\cup\{J\le j<H:j+1>1/(4v)\}.
\]
If the extra interval occurs, its first index is at least $1/(8v)$ and its last is below $t^3/v$. Lemma~\ref{head} applies uniformly. The upper count argument of Proposition~\ref{transfer} gives
$\sup_\theta N_{A_w}(t)\le N_A(t-\log(1-\delta))+o(t)$ for fixed $0<\delta<1$. The endpoints give zero. For $h>0$ take $t=t_k-h$ and $1-\delta=e^{-h/2}$. By \eqref{invert} the upper bound is $k-ht_k/(2bI)+o(t_k)<k$. Thus $\sigma_k^2\le e^h E_k$. Let $h\downarrow0$ and test one fixed irrational point. The maximum exists by Hilbert--Schmidt continuity. For cosine the endpoint weights are all two, which gives both the maximum by output comparison and the limit by Proposition~\ref{transfer}.

\paragraph{Finite time.}
For $\alpha>1$ take $1/(2\alpha)<\gamma<1/2$ and $r=\lceil k^\gamma\rceil$. Extend the finite-time operator by zero. In the omitted time interval the first $r$ columns have rank at most $r$. The remaining squared Hilbert--Schmidt norm is at most
\[
 \pi^{-1}\sum_{n>r}n^{-1-b}e^{-2T n^\alpha}\le C e^{-2Tr^\alpha}.
\]
Thus
$\sigma_{k+r}(\mathcal O_{\theta,\infty})-C e^{-Tr^\alpha}
 \le\sigma_k(\mathcal O_{\theta,T})\le\sigma_k(\mathcal O_{\theta,\infty})$.
Now $E_{k+r}/E_k\to1$ and $e^{-Tr^\alpha}=o(\sqrt{E_k})$. This proves the fixed-position result and the maximum law, testing one irrational point for the sine lower bound. For cosine the comparison with the endpoint is exact on every time interval. At $m=0$ a constant Neumann mode on finite time adds a common positive rank-one term on the output space and interlacing preserves the equivalent. This completes the proof.

\begin{remark}
For $0<\alpha\le1$ the infinite-time conclusions still hold. The preceding finite-time comparison would require both $r=o(\sqrt k)$ and $Tr^\alpha$ of order at least $\sqrt k$. They are incompatible. No finite-time equivalent is asserted in this range.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{countcor}]
Use $P$ of Section~2 with $y_j=j+1$, $j\ge0$. By Theorem~\ref{main} and \cite[Theorem 1.1]{C26}, for either position $v$,
$\sigma_k(\mathcal O_{v,T})^2/\lambda_k(P)\to d_v^b/\pi$.
Put $t_v=2u-\log\pi+b\log d_v$. For each fixed $h>0$, bounding the ratio within factors $e^{\pm h}$ except at finitely many indices gives
\[
 N_P(t_v-h)-O_h(1)\le N_v(\delta)\le N_P(t_v+h)+O_h(1).
\]
The nonzero spectra of $P$ and $A$ agree. By Section~2,
$N_P(t_v\pm h)=L(t_v)\pm ht_v/(bI)+o(u)$.
Divide the error by $u$ and let $h\downarrow0$ to obtain
$N_v(\delta)=L(t_v)+o(u)\sim 2u^2/(bI)$.
Subtracting gives the claim since $t_\theta-t_{\theta'}=b\log(1/d_{\theta'})$ and $I=\pi^2/\alpha$.
\end{proof}

\section{Numerical checks}
The table gives $\sigma_k^2/E_k$ for $m=0$ and $T=\infty$, with the constant mode excluded. The last column gives the limit rounded to four decimal places.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlrrrrrrr}
\toprule
$\alpha$ & basis & $\theta$ & $k=2$ & $10$ & $40$ & $100$ & $200$ & limit\\
\midrule
2 & sine & $1/2$ & 1.0577 & 0.6645 & 0.5722 & 0.5437 & 0.5302 & 0.5000 \\
2 & sine & $1/3$ & 1.0364 & 0.8358 & 0.7660 & 0.7193 & 0.7035 & 0.6667 \\
2 & sine & $\sqrt2-1$ & 1.0494 & 0.9769 & 0.9486 & 0.9854 & 0.9590 & 1.0000 \\
2 & sine & $(\sqrt5-1)/2$ & 1.0439 & 0.9160 & 0.9467 & 0.9578 & 0.9780 & 1.0000 \\
2 & sine & $0.500001$ & 1.0577 & 0.6645 & 0.5722 & 0.6386 & 0.7398 & 1.0000 \\
\midrule
2 & cosine & $0$ & 2.0268 & 2.0143 & 2.0080 & 2.0053 & 2.0038 & 2.0000 \\
2 & cosine & $1/2$ & 0.5067 & 0.5036 & 0.5020 & 0.5013 & 0.5009 & 0.5000 \\
\midrule
4 & sine & $1/2$ & 0.9206 & 0.2586 & 0.1756 & 0.1542 & 0.1448 & 0.1250 \\
4 & sine & $1/3$ & 2.7043 & 0.5377 & 0.4158 & 0.3632 & 0.3382 & 0.2963 \\
4 & sine & $\sqrt2-1$ & 1.3078 & 0.9280 & 1.1385 & 1.0390 & 1.0383 & 1.0000 \\
4 & sine & $(\sqrt5-1)/2$ & 1.8041 & 1.1568 & 1.1554 & 1.0604 & 1.0244 & 1.0000 \\
4 & sine & $0.500001$ & 0.9206 & 0.2586 & 0.2489 & 0.4403 & 0.5348 & 1.0000 \\
\midrule
4 & cosine & $0$ & 4.1596 & 2.7909 & 2.3645 & 2.2237 & 2.1558 & 2.0000 \\
4 & cosine & $1/2$ & 0.2600 & 0.1744 & 0.1478 & 0.1390 & 0.1347 & 0.1250 \\
\bottomrule
\end{tabular}
\end{center}
For the sine sensor at $0.500001=500001/1000000$ the exact limit is $(1-10^{-6})^{\alpha-1}$. For $\alpha=4$ the values through $k=10$ nearly coincide with the midpoint values. At $k=200$ the computed ratio is still only about $0.535$, far below its own limit. The example concerns slow convergence at a fixed position. The sequence in Section 1.2 establishes nonuniformity.

\paragraph{Computation.}
The script \texttt{sensor.py} uses blocks $[M,2M)$ with $M=2^j$, $0\le j<N$, summing directly for $j<j_0$. In the remaining blocks it uses $p$ Gaussian nodes for the discrete uniform measure and adjusts their weights for $\psi(n\theta)^2$. For $z=e^{2\pi i\theta}\ne1$ and any polynomial $f$ of degree below $p$, the polynomial equation $R(n)-zR(n+1)=f(n)$ has a unique solution of degree below $p$ by triangularity. Thus the oscillatory moment is $z^M R(M)-z^{2M}R(2M)$. Taking its real part gives the correction to half the uniform weights. At the cosine endpoint we use the full uniform rule. The corrected weights were positive on the compressed blocks used here.

With nodes $y_i$ and masses $a_i$ including the trigonometric weight, use the Cauchy matrix with entries $v_i v_j/(x_i+x_j)$, $x_i=y_i^\alpha$, $v_i=\sqrt{2a_i/\pi}$. At a largest diagonal pivot $h=x_l$, append the column $\sqrt{2h}v_i/(x_i+h)$ and replace $v_i$ by $v_i(x_i-h)/(x_i+h)$ by the Schur complement formula. Apply a one-sided Jacobi SVD after $r_0$ columns. For $\alpha=2$ the two settings $(N,p,j_0,r_0)$ were $(109,19,10,300)$ and $(125,25,11,350)$. For $\alpha=4$ they were $(80,29,11,470)$ and $(88,32,11,545)$. We report the second run in each case. The maximum absolute changes in the ratios were below $10^{-5}$ and $5\cdot10^{-5}$, respectively. These are numerical consistency checks without certified error bounds.

For sine modes with $\alpha=2$, $m=0$ and $T=\infty$, the computed counts $N_\theta(\delta)$ are
\begin{center}
\begin{tabular}{rrrr}
\hline
$\delta$ & $1/2$ & $1/3$ & $\sqrt2-1$\\
\hline
$10^{-4}$ & 31 & 32 & 33\\
$10^{-8}$ & 126 & 128 & 130\\
$10^{-12}$ & 287 & 291 & 294\\
\hline
\end{tabular}
\end{center}
Both settings $(N,p,j_0,r_0)=(137,24,10,475)$ and $(161,29,11,585)$ in \texttt{counts.py} give these counts. At the smallest threshold the difference between the last and first positions is seven components out of 294. The counts are numerical estimates. For example, at the midpoint the first excluded singular value is about $0.99946\cdot10^{-12}$.
\paragraph{Use of AI.}
OpenAI ChatGPT and Anthropic Claude were used in developing and checking the arguments and drafting the text and preparing numerical checks.


\begin{thebibliography}{9}
\bibitem{Z24} S. Zhanakhmetov, \emph{Sharp spectral asymptotics for diffusion Gramians on perturbed lattices}, \href{https://hexagonmath.org/2612.10091}{Hexagon 2612.10091} (2026).
\bibitem{Z25} S. Zhanakhmetov, \emph{Sharp singular-value asymptotics for the integrated Hausdorff moment operator}, \href{https://hexagonmath.org/2612.10106}{Hexagon 2612.10106} (2026).
\bibitem{C26} S. Zhanakhmetov, \emph{Sharp spectral asymptotics for weighted Cauchy matrices on perturbed grids}, \href{https://hexagonmath.org/2612.10148}{Hexagon 2612.10148} (2026).
\bibitem{Dol} S. Dolecki, \emph{Observability for the one-dimensional heat equation}, Studia Math. \textbf{48} (1973), 291--305.
\bibitem{Green} A. Walton Green, K. Le Balc'h, J. Martin and M.-A. Orsoni,
\emph{On the dimension of observable sets for the heat equation},
Pure Appl. Anal. \textbf{7} (2025), no.~3, 639--660.
\bibitem{HM} Anonymous, \emph{How fast do the singular values of the integrated Hausdorff moment operator decay? A sharp counting law for weighted Cauchy matrices and their finite sections}, Zenodo (2026), \href{https://doi.org/10.5281/zenodo.24734348}{doi:10.5281/zenodo.24734348}.
\end{thebibliography}
\end{document}